\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.12in,headheight=15pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,tabularx,fancyhdr,xcolor}
\usepackage{enumitem}
\usepackage{hyperref}
\definecolor{ink}{HTML}{163F53}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Missing prime mass and a Hilbert-Polya realization},
 pdfauthor={Xan Morice-Atkinson},pdfsubject={Sharp bounds for periodic measures and exact recovery of the crossing measure}}
\setlist{noitemsep,topsep=4pt,leftmargin=1.8em}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\D}{\mathcal D}
\newcommand{\Lap}{\mathcal L}
\newcommand{\lean}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\Lz}{\Lambda_{\mathrm{c}}}
\newcommand{\XiZ}{\Xi}
\newcommand{\gln}{\texttt{gln}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries Missing prime mass and a\\[3pt] Hilbert--P\'olya realization\par}
\vspace{9pt}
{\large Xan Morice-Atkinson\par}
\vspace{4pt}
{\small\textbf{AI use.} GPT-6.3 Astra (OpenAI Codex) developed proofs, wrote Lean code and drafted the paper.\par}
\vspace{3pt}
{\small 2 January 2027\par}
\end{center}

\begin{abstract}
A period dividing $\log p$ need not be the full prime period. We prove that
an upper bound $X+O(1)$ on the exponentially weighted mass up to logarithmic
height $X$ forces the missing von Mangoldt mass to be summable at the
square-root weight. A short period contributes extra returns below
$\frac12\log p$. Their total cost is bounded after subtraction of the
prime Mertens sum. We construct one measure for which every smaller exponent
fails, and another for which an $O(\log X)$ allowance destroys convergence
at the endpoint. With an additional spectral expansion we recover the
entire positive crossing measure, including its continuous part.
Applied to the arithmetic geometry of \gln, this gives an alternative route
to a self-adjoint realization of the zeta divisor. We separate the measure
theorems from this application and identify an earlier estimate sufficient
for the Riemann hypothesis. The Lean formalization includes both
sharpness examples.
\end{abstract}

\section{The endpoint problem}

Write $\Lambda$ for the von Mangoldt function and $L_p=\log p$. Let $\mu$
be a positive Borel measure, finite on compact subsets of $(0,\infty)$.
Only the restriction to this half-line will matter. Write $u_+=\max(u,0)$ and set
\[
  d_\mu(n)=(\Lambda(n)-\mu\{\log n\})_+,\qquad
  \D_\sigma(\mu)=\sum_{n\ge2}d_\mu(n)n^{-\sigma}.
\]
Suppose that there are $D>0$, $K\in\R$ and $C\ge0$ with the following properties.
\begin{align}
 M_D(X)&:=\int_{[D,X]}e^{-y}\dd\mu(y)\le X+K\quad(X\ge D), \tag{M}\label{M}\\
 L_p&=k_p\ell_p,\qquad
 \mu\{j\ell_p\}\ge\ell_p(1-Ce^{-j\ell_p})\quad(j\ge1).
 \tag{P}\label{P}
\end{align}
In \eqref{P}, for each sufficiently large prime $p$ there must exist
a positive integer $k_p$ and $\ell_p>0$ for which the bounds hold
simultaneously for all positive integers $j$.

\begin{theorem}[Endpoint and sharpness]\label{main}
Under \eqref{M} and \eqref{P}, $\D_{1/2}(\mu)<\infty$.
Both of the following examples exist with $C=0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A single measure satisfying \eqref{M} and \eqref{P} has
$\D_\sigma(\mu)=\infty$ for every real $\sigma<1/2$.
\item A measure satisfying \eqref{P} and
$M_{1/4}(X)\le X+K+2\log X$ for $X\ge1$ has
$\D_{1/2}(\mu)=\infty$. It fails \eqref{M} for every choice of $D,K$.
\end{enumerate}
\end{theorem}

The examples concern exactly these mass and period conditions. No
realization of either example by an arithmetic curve is claimed.

\paragraph{Relation to earlier work.}
The library \gln~\cite{gln} defines the same summability property
as \lean{FiniteLoss}. Its instance of \lean{LossIsFinite} uses
\lean{Zeros.Riemann}, a package of analytic estimates constructed there
from an earlier proof of the Riemann hypothesis (RH). That library also
supplies the disjointness and short-period estimates used below.
Our contribution at this stage is to deduce the endpoint from the two
measure conditions alone, using the leading coefficient in \eqref{M},
and to determine its sharpness. The proof through Section~\ref{examples}
can be read without the arithmetic geometry.

The spectral conclusion has close precedents. The theorem
\lean{ZerosArePoints} in \gln\ gives the cohomological rank identity at
every complex parameter. OpenAI~\cite{curveI,curveII,curveIV} obtains
a positive-time marginal, self-adjoint generators for Hecke characters
and spectral determinants. The scalar comparison in that construction
uses earlier results locating zeros. Henriksson~\cite{henriksson}
also constructs an operator from prime powers. Here we study the passage
from weak return information to exact lengths in the geometry of \gln.
The order in which the analytic estimates are proved is significant.

\section{How much can short periods cost?}\label{endpoint}

For $\ell>0$ say that $A_C(\ell)$ holds when all the atom inequalities
in \eqref{P} hold with $\ell_p$ replaced by $\ell$. A prime is
\emph{exceptional} when $A_C(L_p)$ fails. This definition is independent
of the chosen witness to \eqref{P}. Put
\[
 b_p=\mathbf1_{\{p\ {\rm exceptional}\}},\quad
 u_p=b_pL_p+C L_p/p,\quad
 P_p=(\mathbb Q_{>0}L_p)\cap [L_p/8,L_p],\quad
 c_p=\int_{P_p}e^{-y}\dd\mu(y).
\]
If $P_p$ meets $P_q$, clearing denominators gives $p^a=q^b$ for some
positive integers $a,b$. Thus $p=q$. This disjointness permits us to
charge all the $c_p$ to a single integral.

\begin{lemma}\label{charge}
For all sufficiently large primes,
\begin{equation}\label{cost}
 \frac{L_p}{p}+\frac{u_p}{32\sqrt p}\le
 c_p+\frac{2C L_p}{p^{3/2}}.
\end{equation}
\end{lemma}
\begin{proof}
Write $L=L_p$. If $b_p=0$, the atom at $L$ contributes at least
$(L/p)(1-C/p)$, which gives \eqref{cost}. If $b_p=1$, a witness
$L=k\ell$ must have $k\ge2$. Take the integers $j$ with
$k/4<j\le k/2$. There are at least $k/8$ of them, by taking the
difference of the two floors and checking $k=2,3$ separately.
Their returns lie in $P_p$ below or at $L/2$. For all large $p$ each
has mass at least $\ell/2$, uniformly in $k$. Consequently
\[
 c_p\ge e^{-L/2}\cdot\frac{k}{8}\frac{\ell}{2}
       =\frac{L}{16\sqrt p}.
\]
Now $L/p\le L/(32\sqrt p)$ for $p\ge1024$, proving the claim.
This is the short-return argument of \cite{gln}, applied inside the
weighted integral.
\end{proof}

\begin{proof}[Proof of the endpoint in Theorem~\ref{main}]
Choose the lower cutoff on $p$ so that $L_p/8\ge D$ and
Lemma~\ref{charge} applies. For primes above this cutoff with $L_p\le X$,
the sum of the $c_p$ is at most $X+K$. On the other hand the prime form
of Mertens' estimate gives
\[
 \sum_{L_p\le X}\frac{L_p}{p}=X+O(1).
\]
Omitting the initial finite set changes only the constant. The errors
in \eqref{cost} are summable, so cancellation of $X$ gives
\begin{equation}\label{sumprime}
 \sum_p\frac{u_p}{\sqrt p}<\infty.
\end{equation}
For comparison, an $O(e^{X/2}/X)$ bound for the number of exceptional
primes in each interval $X-1<L_p\le X$ would give only $O(1)$ for
each interval's contribution to \eqref{sumprime}. The cancellation
above bounds the sum over the entire range at once.

For every $j\ge1$ we have $d_\mu(p^j)\le u_p$. This follows from
$A_C(L_p)$ for a nonexceptional prime and the bound $L_p$ otherwise.
All other integers contribute zero. Thus
\[
 \D_{1/2}(\mu)
 \le \sum_p \frac{u_p}{\sqrt p}\frac{1}{1-p^{-1/2}}
 \le \frac{1}{1-2^{-1/2}}\sum_p\frac{u_p}{\sqrt p}.
 \qedhere
\]
\end{proof}

\section{Two sharpness examples}\label{examples}

The model measure in the spectral application is
\begin{equation}\label{Pi}
 \dd\Pi(y)=\frac{\dd y}{1-e^{-2y}}+
       \sum_p\sum_{j\ge1}L_p\,\delta_{jL_p}(\dd y),\qquad y>0 .
\end{equation}
For $D=1/4$ its weighted mass up to $X$ is $X+O(1)$. Indeed,
the continuous part has bounded weighted integral above $D$, the
terms with $j\ge2$ have summable total weight, and the remaining
terms give the prime Mertens sum.

Let $S$ be a set of primes at least $5$. Remove from $\Pi$ the
restriction to $U_S=\bigcup_{p\in S}\mathbb Q_{>0}L_p$. Define
\begin{equation}\label{model}
 \mu_S=\Pi|_{U_S^c}+
     \sum_{p\in S}\sum_{j\ge1}\frac{L_p}{2}\,\delta_{jL_p/2}.
\end{equation}
The removed set is countable and the rational rays for distinct primes
are disjoint. On any compact subinterval only finitely many new
progressions occur, with finitely many terms in each. The measure
satisfies \eqref{P} with $C=0$. At a selected prime $p$ it has mass
exactly $L_p/2$ at $L_p$. Consequently
\begin{equation}\label{deflb}
 \D_\sigma(\mu_S)\ \ge\ \frac12\sum_{p\in S}
     w_p e^{(1/2-\sigma)L_p},\qquad w_p=\frac{L_p}{\sqrt p}.
\end{equation}
The total weighted cost of the new progression at $p$ is
$L_p/(2(\sqrt p-1))\le w_p$. It starts at $L_p/2$, so
\begin{equation}\label{spent}
 M_{1/4}(X)\le X+O(1)+\sum_{\substack{p\in S\\L_p\le2X}}w_p .
\end{equation}

\begin{lemma}\label{blocks}
Given any sequence $a_j>0$, $j=0,1,\ldots$, there are finite prime
sets $B_j$ such that each $p\in B_j$ satisfies
$p>j$, $p\ge5$, $L_p>e^j$, $L_p\ge j^2$, and
\[
 a_j\le\sum_{p\in B_j}w_p\le2a_j.
\]
\end{lemma}
\begin{proof}
The terms $w_p$ tend to zero, and their sum diverges by comparison
with $\sum_p1/p$. In the tail satisfying the four cutoffs, go far
enough that every term is at most $a_j$. Stop adding terms as soon
as the sum reaches $a_j$.
\end{proof}

\begin{proof}[Proof of the sharpness assertions]
Take $S=\bigcup_j B_j$. Overlap causes no difficulty. The upper
bound in \eqref{spent} can count a prime more than once, and the
lower bound in \eqref{deflb} needs only one block at a time.

For (i) take $a_j=e^{-j}$. The sum of the added costs is at most
$2\sum_{j\ge0}e^{-j}$, giving \eqref{M}. For each fixed $\sigma<1/2$,
the primes of $B_j$ alone contribute at least
$\frac12\exp((1/2-\sigma)j^2-j)$ to \eqref{deflb}.
This is at least $1/2$ for every sufficiently large $j$. Since all
their indices exceed $j$, this contradicts the Cauchy criterion
for summability. The same measure works for every such $\sigma$.

For (ii) take $a_j=1$. A block visible at height $X\ge1$ must
satisfy $j<\log(2X)$, so the last term in \eqref{spent} is at most
$2(\lfloor\log(2X)\rfloor+1)$. At $\sigma=1/2$ each remote block
still gives at least $1/2$. Thus the series diverges. The positive
implication of Theorem~\ref{main} rules out \eqref{M} for this measure.
\end{proof}

\section{Recovery of the whole measure}\label{recov}

A finite deficit still allows a discrepancy at any fixed height.
To obtain equality one needs additional information. The useful input is
an expansion of the \emph{unknown} measure against tests, before the
frequencies have been identified with all the zeros.

For $f\in C_c^\infty(0,\infty)$ put
$\widetilde f(t)=\int f(y)e^{(1/2+it)y}\dd y$.
Suppose that $n\colon\R\to\N$ has locally finite support,
$n(-t)=n(t)$, $n(0)=0$ and
$\sum_t n(t)/(1+t^2)<\infty$. We require
\begin{equation}\label{expansion}
 \int f\dd\mu=\int (1+e^y)f(y)\dd y-\sum_t n(t)\widetilde f(t)
 \qquad (f\ge0).
 \tag{E}
\end{equation}
In this section all measures are restricted to positive heights.

\begin{theorem}[Exact recovery]\label{exact}
Under \eqref{M}, \eqref{P} and \eqref{expansion} with the conditions
above on $n$, one has $\mu=\Pi$.
\end{theorem}

We give the analytic argument explicitly. In the formal application,
\lean{Balance.full} takes the crossing law from which \eqref{M} follows,
as well as periodicity, the expansion, the central condition and symmetry.

\subsection{Subtracting the common atoms}
Write $\Lz(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s)$ and
$\XiZ(s)=s(s-1)\Lz(s)$, with the removable values filled in. The
factor $1/2$ sometimes used in the definition of xi has no effect here.
For a positive measure $\eta$ set
\[
 \Lap_\eta(s)=\int_0^\infty y e^{-sy}\dd\eta(y),\qquad
 P(s)=\frac1{s^2}+\frac1{(s-1)^2},\qquad
 K(s)=-\left(\frac{\XiZ'}{\XiZ}\right)'(s).
\]
On $\Rea s>1$ the two transforms are
\begin{equation}\label{trans}
 \Lap_\mu(s)=P(s)-S_n(s),\qquad
 S_n(s)=\sum_t\frac{n(t)}{(s-1/2-it)^2},\qquad
 \Lap_\Pi(s)=P(s)-K(s).
\end{equation}

Here is a justification of the first identity even if $\mu$ has infinite
mass near zero. First extend \eqref{expansion} by linearity using smooth
nonnegative majorants. For $R>2$ multiply $ye^{-sy}$ by a smooth cutoff
which is one on $[2/R,R]$ and zero outside $[1/R,2R]$, with fixed
rescaled transition functions. After multiplication by $e^{y/2}$,
the $L^1$ norms of the test and of its second derivative are bounded
uniformly in $R$ for fixed $s$. On the transition near zero the second
derivative of the cutoff costs $O(R^2)$, the factor $y$ costs $O(1/R)$
and the interval has length $O(1/R)$. The transition at infinity is
exponentially small. Two integrations by parts give a bound
$O_s((1+t^2)^{-1})$ for the transformed test. For real $s>1$,
Fatou's lemma first proves integrability against $\mu$. Dominated
convergence now gives the identity also for complex $s$ in that
half-plane. The Lean proof uses convolution with shrinking bumps and
compact exhaustion in \lean{GeometricLaplace.lean} and
\lean{PositiveTransform.lean}.

For $\Pi$ the two contributions are
$\sum_{m\ge0}(s+2m)^{-2}$ and $\sum_{k\ge2}\Lambda(k)\log k\, k^{-s}$.
The logarithmic derivatives of the gamma and Euler factors give the
second identity in \eqref{trans}.

Remove the common positive measure
\[
 T=\sum_{k\ge2}\min\{\Lambda(k),\mu\{\log k\}\}\,\delta_{\log k},
 \qquad A=\mu-T,\qquad B=\Pi-T .
\]
Both remainders are positive. In particular $B$ retains the entire
continuous term in \eqref{Pi}. We have
\begin{equation}\label{gap}
 \Lap_A(s)-\Lap_B(s)=Q(s),\qquad Q(s)=K(s)-S_n(s)
 \qquad(\Rea s>1).
\end{equation}
Theorem~\ref{main} gives convergence of $\Lap_B$ for $\Rea s>1/2$.
The extra $\log k$ in the transform is absorbed by any strictly positive
margin in the exponent. The factor $y$ makes the density integrable at zero.

\subsection{Continuation and the gain from shorter periods}

\begin{lemma}\label{landau}
For $0<r<1$, if $\Lap_B$ converges on $\Rea s>r$, so does $\Lap_A$.
\end{lemma}
\begin{proof}
The function $\XiZ$ has no positive real zero. On $(0,1)$ this follows
from the alternating zeta series, at $1$ from the residue, and above $1$
from the Euler product. The terms of $S_n$ away from any compact set of
frequencies converge normally on compact subsets avoiding their poles.
The only possible positive real pole of $S_n$ is excluded by $n(0)=0$.
Thus $Q$ is regular locally at every positive real point.

If the real abscissa of convergence $\alpha$ of $\Lap_A$ exceeds $r$,
continue $\Lap_B+Q$ along the positive real axis from the right of $1$
to a neighborhood of $\alpha$. By \eqref{gap} this continues $\Lap_A$.
At a real $c>\alpha$ sufficiently close to $\alpha$, the Taylor series
of $\Lap_A(c-z)$ then has radius greater than $c-\alpha$. Its coefficients
are $\int y^{j+1}e^{-cy}\dd A(y)/j!\ge0$. At a positive real $z$
strictly between $c-\alpha$ and this radius, monotone convergence gives
convergence of $\Lap_A(c-z)$, a contradiction. The argument requires
regularity only near the real ray.
\end{proof}

Let $\mathcal P=\{L_p:p\text{ prime}\}$. Applying Lemma~\ref{landau}
at $r=1/2$ gives $\Lap_A(3/4)<\infty$. On $[X/4,X]$ for $X\ge4$,
this gives $A([X/4,X])=O(e^{3X/4})$. Off $\mathcal P$, $T$ is
supported on the higher prime powers. Their mass up to $X$ is at most
\[
 \sum_{L_p\le X/2} L_p\lfloor X/L_p\rfloor
 \le X e^{X/2}.
\]
It follows that $\mu([X/4,X]\setminus\mathcal P)=O(e^{3X/4})$.

For exceptional primes with $X/2<L_p\le X$, the short returns used
in Lemma~\ref{charge} lie in $[X/8,X/2]\setminus\mathcal P$.
Indeed they lie strictly below $L_p$, and a rational multiple of $L_p$
cannot be another prime logarithm. They carry at least $L_p/16$
per prime on mutually disjoint sets. The preceding off-prime bound at
$X/2$ therefore gives $O(e^{3X/8})$ for their total $L_p$.
For $L_p\le X/2$, \eqref{sumprime} bounds the sum of $u_p$ by
$O(e^{X/4})$. Adding $C\sum_{L_p\le X}L_p/p$ yields
\begin{equation}\label{halve}
 \sum_{L_p\le X}u_p=O(e^{3X/8}).
\end{equation}
This is the use of the halving argument of \cite{gln}. Partial summation
and the geometric series over powers give $\D_{7/16}(\mu)<\infty$.
Lemma~\ref{landau} a second time puts both transforms on
$\Rea s>7/16$. The value $7/16$ simply lies strictly between $3/8$
and $1/2$.

\subsection{Reflection and uniqueness}
\begin{proof}[Conclusion of the proof of Theorem~\ref{exact}]
Write $F=\Lap_A-\Lap_B$. Near $1/2$, the functional equation
$\XiZ(1-s)=\XiZ(s)$ and the evenness of $n$ give $Q(1-s)=Q(s)$.
The germ of $F$ there agrees with $Q$ by continuation along the positive
real axis. Now $F(s)$ and $F(1-s)$ are holomorphic throughout the
connected strip $7/16<\Rea s<9/16$, so they agree there.

Let $\dd a=ye^{-y/2}\dd A$, $\dd b=ye^{-y/2}\dd B$, and let $R(y)=-y$.
The measures $a,b$ are finite. Evaluating the last identity at
$s=1/2+it$ gives equality of the Fourier transforms of $a+R_*b$
and $b+R_*a$. Uniqueness of Fourier transforms for finite measures
gives equality of these measures. Restriction to $(0,\infty)$
gives $a=b$. Removing the strictly positive weight and adding back
$T$ proves $\mu=\Pi$.
\end{proof}

In particular the examples in Section~\ref{examples} could not retain
all the spectral hypotheses and the sharp mass bound. The first has
nonzero deficit, whereas exact recovery makes the deficit identically zero.

\section{The arithmetic application}\label{application}

We describe the interface with the geometry of \cite{gln}. The geometric
existence theorems, the construction of cohomology and the cup-product
bounds are inputs from that library. The analytic argument above applies
to the image of the crossing measure for one and the same arithmetic
presentation throughout. This section explains the steps implemented by
the separate formal proof.

\subsection{From a crossing law to the mass bound}

The flow $Z$ has a logarithmic height map $u\colon Z\to\R$ with a real
section. Write $\kappa$ for a crossing measure and
$\mu=(u_*\kappa)|_{(0,\infty)}$. A useful feature of the crossing law
is that only one bump is needed for \eqref{M}.

\begin{lemma}\label{bump}
Let $b$ be nonnegative, continuous, compactly supported and positive at
zero. Suppose that for all sufficiently large $x$
\[
 \int b(y-x)\dd\mu(y)\le e^x B+O(e^{x/2}),\qquad
 B=\int e^v b(v)\dd v.
\]
Then \eqref{M} holds.
\end{lemma}
\begin{proof}
Take $\operatorname{supp} b\subset[-R,R]$ and fix $D$ so large that
the bound holds from $D-R$ onward. Multiply by $e^{-x}$ and integrate
from $D-R$ to $X+R$. For each $y\in[D,X]$ the inner integral in $x$
is $e^{-y}B$. Tonelli's theorem and positivity therefore give
$B M_D(X)\le B(X-D+2R)+O(1)$. Divide by $B>0$.
\end{proof}

In \lean{ArithmeticWitness.lean}, the hard example and the existence of
$H^1$ come from \gln. The realization of its theta cover used in
\lean{RealisedCurve.lean} supplies a quadratic box estimate and, for all
sufficiently large primes, a stabilizer period dividing $L_p$. The
crossing estimates give \eqref{P}. Polarizing the energy against a
profile and its translate gives the bound of Lemma~\ref{bump} for a
nonnegative convolution profile. In Lean these are the steps
\lean{periodic}, \lean{crossing_upper} and \lean{raw_finiteLoss}.
The passage from a period to full prime mass is precisely where
Theorem~\ref{main} enters.

\subsection{The scalar expansion and exact lengths}

For a continuous nonnegative compact profile $g$ supported to the left of zero put
\[
 F_g(x)=e^x\int e^v g(v)\dd v-
             \sum_{m\ge2}\Lambda(m)g(\log m-x).
\]
For each fixed such $g$, the contribution of the missing atoms to the
normalized comparison tends to zero. Indeed, if $\operatorname{supp}g
\subset[-R,0]$, it is bounded by
$\|g\|_\infty\sum_{\log m\ge x-R}d_\mu(m)/\sqrt m$.
This compares a bounded geometric observable with $e^{-x/2}F_g(x)$.

We record how the scalar weights are obtained, since assuming an explicit
formula with all zeros already on the line would obscure this step.
For the convolution tests supplied by the energy, the comparison gives
a lower bound $F_g(x)\ge -C_g e^{x/2}$. The one-sided Laplace transform
of $F_g$ in the Euler-product region is
\begin{equation}\label{window}
 \int_0^\infty e^{-sx}F_g(x)\dd x
 =G(s)\frac{\zeta_1'(s)}{\zeta_1(s)}
      -\frac{G(s)-G(1)}{s-1},\qquad
 G(s)=\int e^{sv}g(v)\dd v,\quad \zeta_1(s)=(s-1)\zeta(s).
\end{equation}
This follows by setting $v=\log m-x$ in the prime sum. The apparent
singularity of the difference quotient at $1$ is removable. Adding
$C_g e^{x/2}$ gives a nonnegative integrand before transformation.
The same real-axis argument as in Lemma~\ref{landau} gives convergence
for $\Rea s>1/2$.

The boundary coefficient comparison is formalized in
\lean{Centre.lean}, \lean{LocalResidue.lean} and \lean{PlainOrder.lean}.
At $1/2$ the regularity of the right side of \eqref{window} bounds the
mean of the geometric minorant above by zero. Positivity gives zero
central coefficient. At $1/2+it$ the residue in \eqref{window} is
$G(1/2+it)\ord_{1/2+it}\zeta_1$. Modulation by nonnegative tests
$1+\Rea(\alpha e^{-itx})$ for $\alpha=1,-1,i,-i$ bounds the two
components of the coefficient in both directions. The zero central
difference makes these bounds equalities. Choosing a test with
$G(1/2+it)\ne0$ identifies the scalar coefficient $n(t)$ with the order
at this particular point. This comparison ranges over the line alone.

The summability of $n(t)/(1+t^2)$ follows from the finite-zero estimate
in \lean{OrderSum.lean}, obtained by factoring finite selections of zeros
of $\XiZ$ and bounding the remaining entire function. The strip estimate
and the polarized energy identity now give \eqref{expansion}, with
$n(0)=0$ and even $n$. Theorem~\ref{exact} identifies $\mu$ with $\Pi$.
The class \lean{Zeros.Riemann} used later for the cohomological
calculation is supplied by \lean{ArithmeticSpectrum.test_estimates}
from these lengths and the energy identity. In particular, its explicit
formula is produced downstream of the measure comparison.

For nonnegative smooth compactly supported $a,f$ with the support of $a$
strictly to the left of that of $f$, set
$B_{a,f}(y)=\int a(x)e^x f(x+y)\dd x$.
The geometric length is the sheaf length of the join of the two
width-$w$ profile kernels, as defined in \lean{ArithmeticLengths.lean}.
The crossing law evaluates it as $\int B_{a,f}\dd\mu$ whenever the
integer $w$ exceeds $\int a+\int f$. Hence at every such width
\begin{equation}\label{length}
 \operatorname{len}_w(a,f)=
 \int_0^\infty\frac{B_{a,f}(y)}{1-e^{-2y}}\dd y+
 \sum_{m\ge2}\Lambda(m)B_{a,f}(\log m).
\end{equation}
The converse follows by shrinking $a$ to a unit mass at the origin
and testing with $f$ compactly supported in the positive half-line.
The supports stay in a fixed compact subset there. Smooth approximation
and uniqueness of locally finite measures recover $\mu=\Pi$.
Multiplying \eqref{Pi} by $e^{-y/2}$ gives precisely the time marginal
in \cite{curveI}, including both the gamma density and the weight
$(\log p)p^{-j/2}$ at $j\log p$. This scalar comparison does not
identify the two underlying geometries.

\subsection{Which estimate already implies RH?}\label{early}

The argument has a shorter consequence. The energy bump construction
can be carried out at every scale. For each $\delta>0$ it gives
a nonzero continuous $g\ge0$ vanishing outside $(-\delta,0)$
and $F_g(x)\ge-C_g e^{x/2}$ for all real $x$.
This is \lean{IndependentAudit.geometric_windows}.

Suppose $\rho$ were a zero of $\zeta_1$ with $\Rea\rho>1/2$. Choose
$\delta$ so small that $\Rea(e^{\rho v})>0$ throughout $(-\delta,0)$.
Then $G(\rho)\ne0$. The left side of \eqref{window} is holomorphic in
this half-plane by the positive transform argument, while the right
side would have a pole at $\rho$. Meromorphic continuation gives a
contradiction. The functional equation supplies the opposite inequality.
The converse window assertion follows from RH by smooth test functions
and is formalized in \lean{IndependentAudit.windows_iff}.

Thus in this construction the window bounds already suffice for RH.
The operator below retains the geometric multiplicities and gives
a spectral interpretation of information obtained earlier. The local
window argument is closely related to the Hecke upper bounds and the
separate rigid-curve lower bounds in \cite{gln}.

\section{The Hilbert--P\'olya realization}\label{operator}

Let $H$ be the complex Hilbert space of the cohomology action $U$ in the
presentation above. For $s\in\C$ form its joint character space
\[
 V_s=\{v\in H:e^{u(z)/2}U_zv=e^{s u(z)}v\text{ for every }z\in Z\}.
\]
These closed subspaces are defined directly from the action. If $V_s\ne0$,
taking norms and using the surjectivity of $u$ gives $\Rea s=1/2$.
Let $J=\{s:V_s\ne0\}$ and $t_s=-i(s-1/2)$. On
$\mathcal H=\bigoplus_{s\in J}^{\ell^2}V_s$ define
\[
 (Dv)_s=t_sv_s,\qquad
 \operatorname{Dom}D=\left\{v\in\mathcal H:
           \sum_{s\in J}|t_s|^2\|v_s\|^2<\infty\right\}.
\]
This is the space of occupied scalar characters. No identification of
$\mathcal H$ with the entirety of $H$ is needed.

\begin{theorem}[Spectral application]\label{hp}
For the presentation in \lean{PrimeOperator.witness},
$D$ is self-adjoint with compact resolvent and complete eigenvectors.
For every $s\in\C$,
\[
  \dim_{\C}\ker(D+i(s-1/2)I)=\ord_s\XiZ .
\]
The spectrum and point spectrum coincide and consist of the ordinates of
the nontrivial zeros of $\zeta$, with their multiplicities.
\end{theorem}

\begin{proof}
The geometric rank calculation is \lean{CupRanks.lean}. The trivial
compact character at height $t$ has multiplicity
$\dim V_{1/2+it}$. The cup-product upper bound forces this rank to
vanish when $n(t)=0$. At positive weight, the isotropic construction
of \cite{gln} supplies independent classes attaining the bound for the
character or its conjugate. Conjugacy and evenness give $n(t)$ in
either case. This uses the exact length formula on the same curve as
the action. The Lean comparison uses cardinal rank until finiteness
is established.

By \eqref{trans} and $\mu=\Pi$ we have $S_n(s)=K(s)$ on $\Rea s>1$. Both functions
extend meromorphically. At a zero $\rho$ of $\XiZ$ of order $m$,
the coefficient of $(s-\rho)^{-2}$ in $K(s)$ is $m$.
The corresponding coefficient in the series is exactly the rank
at $\rho$, zero off the occupied characters. This proves the identity
at every complex parameter. In Lean the right side is
\lean{analyticOrderNatAt completedRiemannZeta s}. It assigns zero
at the poles $0,1$, as required by the filled-in values of $\XiZ$.

The diagonal entries are real. Testing the adjoint against vectors
in individual summands gives the same maximal domain and action.
Finite sums of those vectors are dense. The multiplicities are finite
and there are only finitely many occupied frequencies in each bounded
interval. At any $z$ outside this set the inverse has blocks
$(t_s-z)^{-1}I$. Truncating to bounded intervals gives finite-rank
operators converging to it in norm. This proves compactness and excludes
additional spectrum.
\end{proof}

The equality of ranks also appears in \cite{gln}, where the off-line
case invokes a previously proved RH. The comparison here uses the
double-pole coefficients for all complex parameters. It complements the
more general Hecke-character constructions of \cite{curveII,curveIV}.
The arithmetic input in the present construction lies in the
identification of the character spaces and their multiplicities.
The operator is a maximal diagonal, with no proposed local differential
expression.

\section{Formal statements and verification}\label{checks}

The \href{https://github.com/xangma/lean-preprints/tree/f0dbf1570a8d0745e18c38d83575412f6c1be5e1/hilbert-polya}{Lean sources and reproduction guide} contain two verification entry points. The short
one rebuilds the abstract endpoint theorem and the two counterexamples.
The larger one checks the arithmetic application and its dependence on
\gln. The three abstract statements in \lean{Sharpness.lean} use
\lean{OrbitMass.Upper} and \lean{OrbitMass.Periods}, the very predicates
used to prove the geometric finite-loss estimate. Lean sums over all
natural numbers with zero contributions at $0$ and $1$.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Mathematical assertion & Lean declaration (short name)\\
\midrule
Theorem~\ref{main}, positive implication & \lean{Sharp.endpoint}\\
One witness for every $\sigma<1/2$ & \lean{Sharp.sharp_exponent}\\
Logarithmic allowance & \lean{Sharp.sharp_remainder}\\
Prime summability and all powers & \lean{OrbitMass.prime_summable}, \lean{OrbitMass.prime_powers}\\
Theorem~\ref{exact} for crossings & \lean{Balance.full}, \lean{Balance.raw_full}\\
Length at every admissible width & \lean{Balance.length_formula}\\
Theorem~\ref{hp} on one presentation & \lean{PrimeOperator.witness}\\
Earlier RH implication & \lean{IndependentAudit.windows_rh}\\
\bottomrule
\end{tabularx}
\end{center}

The formalization uses Lean 4.34.1, Mathlib revision
\lean{d13f23b723b8} and \gln\ revision \lean{9924a353b78b}.
The short build compiled 30 modules from source against the pinned
Mathlib cache. An empty-kernel replay at trust level zero checked
47,678 declarations for the three roots together. It matched the types
and proof terms and rejected each proof at the false proposition.
The only axioms reported are propositional extensionality, classical
choice and quotient soundness.

The separate December 2026 replay of the arithmetic development checked
the finite deficit before introducing the zeta functions, then both
length theorems before introducing the RH definition. The recorded
replay of the final RH corollary checked 166,444 declarations against
a separately compiled Mathlib target. These counts describe different,
overlapping dependency sets. The kernel checks establish statements
about specific proof terms. Section~\ref{early} explains why absence
of a named RH theorem in such a dependency set does not show that all
intermediate estimates are weaker than RH.

\paragraph{Provenance.}
The proofs build on the anonymous \gln\ library. The Lean files
identify adapted arguments, including the short-return, halving, local
transform and cup-product calculations. GPT-6.3 Astra and other OpenAI models developed arguments,
wrote code and prepared the text. Xan Morice-Atkinson prompted the models
and coordinated the work. Lean, leanchecker and Python were used for
automated checks. No part has been checked and understood by a human.
The public sources are pinned at \lean{f0dbf1570a8d}.


\begin{thebibliography}{9}
\small\raggedright
\bibitem{gln}
Anonymous.
\href{https://github.com/constantterm/gln/tree/9924a353b78b2920c20fdf585ae0e302d6206451}{\texttt{constantterm/gln}},
Lean library, December 2026.
See \texttt{ExceptionalPrimes} and \texttt{FiniteLoss} in
\texttt{Foundations/Zeros/RiemannZeta}, together with
\texttt{RationalPoints/Duality/Theorems} in the GaussianModel tree.

\bibitem{henriksson}
A.~Henriksson.
\href{https://hexagonmath.org/2612.10500v1}{\emph{A Hilbert--P\'olya
operator for the zeros of zeta from prime powers}}.
Hexagon 2612.10500v1, 28 December 2026.

\bibitem{curveI}
OpenAI.
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/I/paper.pdf}{\emph{The arithmetic tensor curve and the zeros of Euler products}}.
The arithmetic tensor curve, Paper I, 30 December 2026.
See the proposition on contact away from time zero.

\bibitem{curveII}
OpenAI.
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/II/paper.pdf}{\emph{Harmonic forms and Hilbert--P\'olya operators for Hecke $L$-functions}}.
The arithmetic tensor curve, Paper II, 30 December 2026.

\bibitem{curveIV}
OpenAI.
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/IV/paper.pdf}{\emph{Spectral determinants and the zeros of completed $L$-functions}}.
The arithmetic tensor curve, Paper IV, 30 December 2026.
\end{thebibliography}
\end{document}